\documentclass[11pt]{article}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,microtype}
\usepackage{enumitem}
\usepackage[hidelinks,breaklinks=true,hypertexnames=false]{hyperref}
\usepackage{xurl}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\numberwithin{equation}{section}
\usepackage{accsupp}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{equivasymptotic}{224D}
  \pdfglyphtounicode{greatermuch}{226B}
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenleftBig}{0028}
  \pdfglyphtounicode{parenleftbigg}{0028}
  \pdfglyphtounicode{parenleftBigg}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{parenrightBig}{0029}
  \pdfglyphtounicode{parenrightbigg}{0029}
  \pdfglyphtounicode{parenrightBigg}{0029}
  \pdfglyphtounicode{bracketleftbig}{005B}
  \pdfglyphtounicode{bracketleftBig}{005B}
  \pdfglyphtounicode{bracketleftbigg}{005B}
  \pdfglyphtounicode{bracketleftBigg}{005B}
  \pdfglyphtounicode{bracketrightbig}{005D}
  \pdfglyphtounicode{bracketrightBig}{005D}
  \pdfglyphtounicode{bracketrightbigg}{005D}
  \pdfglyphtounicode{bracketrightBigg}{005D}
  \pdfglyphtounicode{floorleftbig}{230A}
  \pdfglyphtounicode{floorleftBig}{230A}
  \pdfglyphtounicode{floorleftbigg}{230A}
  \pdfglyphtounicode{floorleftBigg}{230A}
  \pdfglyphtounicode{floorrightbig}{230B}
  \pdfglyphtounicode{floorrightBig}{230B}
  \pdfglyphtounicode{floorrightbigg}{230B}
  \pdfglyphtounicode{floorrightBigg}{230B}
  \pdfglyphtounicode{ceilingleftbig}{2308}
  \pdfglyphtounicode{ceilingleftBig}{2308}
  \pdfglyphtounicode{ceilingleftbigg}{2308}
  \pdfglyphtounicode{ceilingleftBigg}{2308}
  \pdfglyphtounicode{ceilingrightbig}{2309}
  \pdfglyphtounicode{ceilingrightBig}{2309}
  \pdfglyphtounicode{ceilingrightbigg}{2309}
  \pdfglyphtounicode{ceilingrightBigg}{2309}
  \pdfglyphtounicode{radicalbig}{221A}
  \pdfglyphtounicode{radicalBig}{221A}
  \pdfglyphtounicode{radicalbigg}{221A}
  \pdfglyphtounicode{radicalBigg}{221A}
  \pdfglyphtounicode{braceleftbig}{007B}
  \pdfglyphtounicode{braceleftBig}{007B}
  \pdfglyphtounicode{braceleftbigg}{007B}
  \pdfglyphtounicode{braceleftBigg}{007B}
  \pdfglyphtounicode{bracerightbig}{007D}
  \pdfglyphtounicode{bracerightBig}{007D}
  \pdfglyphtounicode{bracerightbigg}{007D}
  \pdfglyphtounicode{bracerightBigg}{007D}
  \pdfglyphtounicode{producttext}{220F}
  \pdfglyphtounicode{productdisplay}{220F}
  \pdfglyphtounicode{summationtext}{2211}
  \pdfglyphtounicode{summationdisplay}{2211}
  \pdfglyphtounicode{uniontext}{22C3}
  \pdfglyphtounicode{uniondisplay}{22C3}
  \pdfglyphtounicode{logicalandtext}{22C0}
  \pdfglyphtounicode{logicalanddisplay}{22C0}
\fi
\newcommand{\copyeq}[2]{\BeginAccSupp{method=escape,ActualText={\detokenize{#1}}}#2\EndAccSupp{}}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}

\newcommand{\K}{\mathcal K}
\newcommand{\G}{\mathcal G}
\newcommand{\cP}{\mathcal P}
\newcommand{\cZ}{\mathcal Z}

\newcommand{\markr}{\mathsf{\#}}
\newcommand{\Om}{\mathcal O}
\newcommand{\tr}{\mathsf T}
\newcommand{\id}{\mathrm{Id}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\im}{\operatorname{im}}

\newcommand{\sm}{\smallsetminus}
\newcommand{\ind}{\mathbf 1}
\title{Zero-Energy Lengths and Multiplicities\\of Quantum Spin Rings}
\author{Akihiro Koide\\[2pt]\small
\href{https://orcid.org/0009-0002-8391-3480}{ORCID: 0009-0002-8391-3480}}
\date{}
\hypersetup{pdftitle={Zero-Energy Lengths and Multiplicities of Quantum Spin Rings},pdfauthor={Akihiro Koide}}

\begin{document}
\maketitle
\begin{abstract}
Which lengths of a spin ring admit a zero-energy state, and what can the dimension of that space be at each length? We allow any finite local dimension and use a single rational nearest-neighbor projector on all oriented edges at all lengths. We characterize the multiplicity sequences as nullities of bounded-width linear systems with references computable in linear space. The admissible lengths are exactly the zero sets of signed path counts in nondeterministic linear space. Every such set can be realized with a single zero-energy line at each admissible length. If one forbidden direction varies in a rational plane, a polynomial version gives the joint classification in length and parameter. Length two admits at most two exceptional contributions, each at a rational parameter. We also classify the four parameter sets for existence at some, infinitely many, all sufficiently large, and all lengths. They admit simultaneous realizations with polynomial open-chain nullity and logarithmic interval entropy. A bound on the overlap with states of low Schmidt rank follows from the distribution of the block lengths.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

A single interaction can have a one-dimensional zero-energy space at every prime length and no zero-energy state at any composite length. It can do so while the corresponding open chain has a zero-energy state at every length. Even the cyclic shift acts trivially on the surviving lines. This example, proved below, illustrates a distinction between recognizing a length and counting states at that length. For instance, a computation based at a marked site can test the length correctly yet introduce a separate copy of the solution space at each of the $n$ possible origins. Even dividing this count by $n$ would give no local rule realizing the desired multiplicity.

We study a one-dimensional ring with a finite-dimensional spin at each site and the same two-site orthogonal projector on each oriented edge. The entries of the projector are rational in a fixed product basis. We allow the local dimension to depend on the sequence to be realized. We determine both the multiplicity sequence and its support in computational terms. The multiplicity problem leads to uniform systems of sparse linear equations. For the support, cancellation of paths gives a description involving only a machine on a unary input. In particular, the ability to test whether a multiplicity is positive does not require keeping that multiplicity in a realization of the same support.

\subsection{Prior work}

Shiraishi established a finite cutoff and decidability at fixed local dimension for open square lattices \cite[Theorem~1 and Corollary~2]{ShDec}, with a finite-test result for general graph sequences in the supplementary Theorem~S.3. The distinction between a finite cutoff at fixed dimension and an algorithm producing cutoffs as dimension varies is important here. Ercan proved uniform undecidability for open chains \cite[Theorem~1]{ErOpen}. On rings, Ercan \cite[Theorems~1 and~2]{ErRing} encoded recursively enumerable sets at fixed local dimension by varying a single forbidden direction with an integer parameter, with existence at some length and existence at arbitrarily large lengths equivalent in the construction. The all-length problem there starts at length three and allows the dimension to vary. His elliptic-curve constraint \cite[Lemma~3]{ErRing} is a central ingredient below.

Shiraishi \cite[Theorem~2.2]{ShRing} constructed an interaction for which a prescribed single length $L$ admits zero energy, with multiplicity $20L(L-1)$ in dimension $42$. The rational version in \cite[Corollary~5.3]{ShRing} has dimension $34$ and multiplicity $16L(L-1)$. We use the idea of excluding multiple marks by a collision and enforcing a consistency condition around the ring, as in \cite[Sections~4.2--4.3]{ShRing}. Our question is to prescribe the entire sequence of nullities, including its values at the shortest lengths. We let the local dimension depend on the specified rule.

The construction in \cite[Proposition~6.6]{ShRing} admits site-dependent matrix product states of bond dimension two. For the same singleton set of lengths, our construction forces the bond dimension needed for a fixed positive squared overlap to grow with the prescribed length. This requirement depends on the realization, as Corollary~\ref{cor:main-overlap} shows.

There are related complexity questions for Hamiltonians. Gottesman and Irani \cite[Theorem~2.5]{GI} encode computation in the binary specification of the chain length in a translationally invariant energy promise problem. Brown, Flammia and Schuch \cite{BFS} study counting problems for ground-state degeneracy and the density of states. Undecidability results for the spectral gap in one dimension \cite{BCPre} and for phase diagrams \cite{BCW} concern thermodynamic properties. Our invariant is the exact kernel of a positive matrix at each finite length. No separation between zero and the next eigenvalue is assumed.

\subsection{The construction}

Three sources of extra dimension have to be controlled. First, the computational equations apply to every tape configuration. Even a cycle unreachable from a correct input would contribute a free variable. We arrange that all configurations flow to prescribed terminal cycles, and use equality of amplitudes along each transition. Second, a ring has no distinguished starting point. A constraint on an auxiliary tensor factor forces the presence of a mark, and local moves of the boundaries between sites identify all copies of the rooted computation. Third, a single moving forbidden vector must impose many independent scalar equations. We reserve two entries of a two-site tensor for their common local part and put the equation index in the remaining sites. At length two there are no remaining sites. Exchange symmetry gives an exact replacement for this argument.

The proofs separate the algebraic construction from the space bounds. Sections~\ref{sec:tape}--\ref{sec:pack} realize the nullities. Section~\ref{sec:paths} eliminates the linear systems from the support criterion. Sections~\ref{sec:move} and~\ref{sec:sets} treat the parameter and the four length quantifiers. Section~\ref{sec:open} bounds the open-chain dimension in the last construction and derives the entropy and overlap estimates.

\section{Classification theorems}\label{sec:statements}

\subsection{A fixed interaction}

Let $V=\C^D$ with its standard orthonormal basis. By a rational projector we mean a symmetric idempotent with entries in $\Q$. For such a projector $P$ on $V\otimes V$, put
\begin{equation}\label{eq:H}
 \copyeq{H_n(P) = sum_(i in Z/nZ) P_(i,i+1), K_n(P) = ker H_n(P), g_P(n) = dim K_n(P)}
 {H_n(P)=\sum_{i\in\Z/n\Z}P_{i,i+1},\qquad
 \K_n(P)=\ker H_n(P),\qquad g_P(n)=\dim\K_n(P).}
\end{equation}
We use $n\ge2$. The pair has the indicated order. Thus at length two both $P$ and $FPF$ occur, where $F$ exchanges the factors. The squared norms $\copyeq{||P_(i,i+1) psi||^2}{\|P_{i,i+1}\psi\|^2}$ sum to the energy form, so $\K_n$ is the common kernel. A length is \emph{admissible} if $g_P(n)>0$. All multiplicities are over $\C$. We write $S_n$ for translation by one site and $\G_n(P)$ for the open-chain kernel with the edge from $n$ to $1$ omitted, with $\G_1(P)=V$. We make no assertion about the multiplicity of a strictly positive ground energy.

\begin{definition}\label{def:matrix}
A \emph{uniform linear system} consists of fixed nonempty finite alphabets $X,Y$, a fixed list $c_1,\ldots,c_b$ of rationals, and deterministic maps $\pi_j$ computing the references in the equations
\begin{equation}\label{eq:rows}
 \copyeq{(M_n z)_y = sum_(j=1)^b c_j z_(pi_j(y)) = 0, y in Y^n, z_bottom = 0}
 {(M_nz)_y=\sum_{j=1}^b c_j z_{\pi_j(y)}=0
 \quad(y\in Y^n),\qquad z_{\bot}=0.}
\end{equation}
The unknowns are $z_x$ for $x\in X^n$. On $Y^n$ each $\pi_j$ takes values in $X^n\cup\{\bot\}$ and is computed by one machine halting on every input in space $O(n)$. A \emph{polynomial system} has the same definition with $c_j\in\Q[t]$. The references are independent of $t$.
\end{definition}

The width $b$ bounds the number of terms in a row, with repeated references allowed. A choice among finitely many coefficients is implemented with one position for each choice, using $\bot$ elsewhere. Indices of $O(n)$ bits, including a bounded number of tags, can be stored in words of length $n$ by enlarging the alphabets. When padding is used, each unused column is forced to zero by a separate equation and unused rows are zero. One may thus work directly with shorter valid indices. In applying a space bound to a reference machine we include its input layout, a computable bound on the occupied cells and the output convention in its description. The constructions require no procedure for recognizing whether an arbitrary machine meets such a bound.

\begin{theorem}[Exact multiplicities]\label{thm:static}
The sequences of zero-energy multiplicities of fixed rational projectors, over all finite local dimensions, are exactly the nullity sequences of uniform linear systems. Given such a system, a single projector can be constructed with
\begin{equation}\label{eq:static}
 \copyeq{K_n(P) isomorphic to ker M_n, S_n restricted to K_n(P) = Id (n >= 2)}
 {\K_n(P)\simeq\ker M_n,\qquad S_n|_{\K_n(P)}=\id
 \quad(n\ge 2).}
\end{equation}
Every open chain for this projector admits a zero-energy state.
\end{theorem}

The isomorphism is linear. Norms and positive eigenvalues need not be preserved. In the easy direction, encode a row of $P_{i,i+1}\psi=0$ by the output basis word and a mark at $i$. Use a zero row for a word with the wrong number of marks. The summands change only two letters, so the references have the required uniformity. The converse will be proved in Section~\ref{sec:pack}.

\begin{definition}\label{def:count}
On input $1^n$ a nondeterministic machine uses space $O(n)$ and halts on every branch with output $-1$, $0$ or $1$. Its \emph{signed path count} $G(n)$ is the sum of the outputs over the computation tree. Paths that merge in the configuration graph are counted separately.
\end{definition}

\begin{theorem}[Admissible lengths]\label{thm:paths}
For a set $L$ of integers at least two, the following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=2pt]
\item $L$ is the set of admissible lengths of a rational projector.
\item $L$ is the zero set of a signed path count on those inputs.
\item A rational projector has multiplicity $\ind_L(n)$ at every ring length. Translation fixes each zero-energy vector, and all open lengths admit zero energy.
\end{enumerate}
The conversions are effective.
\end{theorem}

\begin{example}\label{ex:primes}
Testing divisibility by successive integers on unary input uses logarithmic space. Returning zero for a prime and one otherwise proves the introductory example by Theorem~\ref{thm:paths}. More generally, any sequence of nonnegative integers bounded by $c^n$ for a fixed integer $c\ge 2$ and computable in binary in linear space can be realized exactly. Use one coordinate per $n$-digit word in base $c$, cancel those whose indices, starting from zero, are at least the desired value, and apply Theorem~\ref{thm:static}.
\end{example}

\subsection{One moving direction}

Fix a rational projector $P_*$ and a rational orthonormal pair $u,v$ in its kernel. Throughout the paper a varying interaction means
\begin{equation}\label{eq:pencil}
 \copyeq{P(t) = P_* + (u - t v)(u - t v)^T / (1 + t^2), t in R}
 {P(t)=P_*+\frac{(u-tv)(u-tv)^{\tr}}{1+t^2},\qquad t\in\R.}
\end{equation}
The range is the orthogonal sum of the fixed range of $P_*$ and one moving line. In particular the rank is constant and the entries are rational for rational $t$. For fixed $n$ write $g_n(t)=g_{P(t)}(n)$ and $Z_n=\{t:g_n(t)>0\}$.

\begin{theorem}[Joint classification in length and parameter]\label{thm:pencil}
A collection of functions $g_n$ is realized by one family \eqref{eq:pencil} if and only if both of the following conditions hold.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=3pt]
\item For the lengths from three onwards there is one polynomial system with
\begin{equation}\label{eq:tail}
 \copyeq{g_n(t) = dim ker M_n(t) for n >= 3 and t in R}
 {g_n(t)=\dim\ker M_n(t)\qquad(n\ge 3,\ t\in\R).}
\end{equation}
\item There are a nonnegative integer $b_0$ and a list of at most two rational numbers $r_1,\ldots,r_h$, with repetitions allowed, such that
\begin{equation}\label{eq:short}
 \copyeq{g_2(t) = b_0 + sum_(i=1)^h 1_(t=r_i), 0 <= h <= 2}
 {g_2(t)=b_0+\sum_{i=1}^h\ind_{\{r_i\}}(t),\qquad 0\le h\le 2.}
\end{equation}
\end{enumerate}
These data can be prescribed independently. The construction realizes a linear isomorphism with the kernel in \eqref{eq:tail}, with trivial translation action there. Every open length admits zero energy for every parameter.
\end{theorem}

For example, from length three onwards a single scalar row with coefficient $t^2-2$ allows exactly $\sqrt2$ and $-\sqrt2$ at each length. Neither can be an isolated exceptional parameter at length two. The two exceptional contributions in \eqref{eq:short} come from the two eigenspaces of $F$.

\subsection{Four ways to quantify over lengths}

For the moment take the length range to start at three. Put
\begin{equation}\label{eq:four}
 \copyeq{U = union Z_n, I = limsup Z_n, C = liminf Z_n, A = intersection Z_n (n >= 3)}
 {U=\bigcup_{n\ge3} Z_n,\quad I=\limsup_{n\to\infty} Z_n,\quad
 C=\liminf_{n\to\infty} Z_n,\quad A=\bigcap_{n\ge3} Z_n.}
\end{equation}
Thus $I$ means infinitely many lengths and $C$ all sufficiently large lengths. Let $\cP$ consist of primitive irreducible integer polynomials of positive degree with positive leading coefficient and at least one real root. Write $\cZ(E)$ for the union of all real roots of members of $E\subseteq\cP$. The classes $\Sigma^0_1,\Pi^0_2,\Sigma^0_2$ refer to membership tests of the form $\exists i$, $\forall i\,\exists j$, $\exists i\,\forall j$, respectively, applied to computable predicates on the coefficient list and the indicated natural numbers. Thus $\Sigma^0_1$ means computably enumerable.

\begin{theorem}[Simultaneous parameter sets]\label{thm:four}
The possible quadruples in \eqref{eq:four} are exactly those satisfying
\begin{equation}\label{eq:inclusion}
 \copyeq{A subseteq C subseteq I subseteq U subseteq R}
 {A\subseteq C\subseteq I\subseteq U\subseteq\R}
\end{equation}
and the conditions in the table. For a proper set $S$ in the first column, $\copyeq{E_S subseteq P}{E_S\subseteq\cP}$ is the set of polynomials for its real conjugacy classes. Subject to the inclusions, there are no further joint conditions.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Set & Possible form & Restriction in the second case\\
\midrule
$U$ & $\R$ or $\copyeq{Z(E_U)}{\cZ(E_U)}$ & $\copyeq{E_U in Sigma^0_1}{E_U\in\Sigma^0_1}$\\
$I$ & $\R$ or $\copyeq{Z(E_I)}{\cZ(E_I)}$ & $\copyeq{E_I in Pi^0_2}{E_I\in\Pi^0_2}$\\
$C$ & $\R$ or $\copyeq{Z(E_C)}{\cZ(E_C)}$ & $\copyeq{E_C in Sigma^0_2}{E_C\in\Sigma^0_2}$\\
$A$ & $\R$ or $\copyeq{Z(E_A)}{\cZ(E_A)}$ & $\copyeq{E_A}{E_A}$ is finite\\
\bottomrule
\end{tabular}
\end{center}
One family suffices for all four sets. At every length from three onwards its ring kernel has dimension at most one and translation acts trivially. There are positive constants $B,d$ for which
\begin{equation}\label{eq:open}
 \copyeq{1 <= dim G_n(P(t)) <= B (1+n)^d for all n >= 1 and t in R}
 {1\le\dim\G_n(P(t))\le B(1+n)^d\qquad(n\ge1,\ t\in\R).}
\end{equation}
For $n\ge3$ with nonzero kernel, let $\rho_j$ be the reduced density matrix of any unit zero-energy vector on a contiguous interval of $j$ sites. Uniformly in the length, interval and parameter,
\begin{equation}\label{eq:ent}
 \copyeq{rank rho_j >= 2j+1, S(rho_j) = Theta(log(j+1)) for 1 <= j <= n/2}
 {\rank\rho_j\ge 2j+1,\qquad S(\rho_j)=\Theta(\log(j+1))
 \qquad(1\le j\le n/2),}
\end{equation}
where $\copyeq{S(rho) = -Tr(rho log rho)}{S(\rho)=-\operatorname{Tr}(\rho\log\rho)}$ uses natural logarithms.
\end{theorem}

If length two is included, take any quadruple in the theorem and any independently allowed set $Z_2$ from \eqref{eq:short}. Replace $U$ by $U\cup Z_2$ and $A$ by $A\cap Z_2$, leaving $I,C$ unchanged. This gives all possibilities. Equivalently, the table and inclusions remain necessary, with one extra restriction when $U$ is proper. Section~\ref{sec:sets} gives that restriction and proves sufficiency.

\section{Linear equations on a marked interval}\label{sec:tape}

A local amplitude equation is a linear relation among the coefficients of basis words differing only on a specified interval. It is imposed for every fixed basis word on the complementary positions. Thus a forbidden word means that every coefficient with this local word is zero. A directed rewrite will denote equality of the two amplitudes. The direction is used to analyze these equalities.

\begin{lemma}[Computation from a mark]\label{lem:tape}
Consider a mark $\markr$ followed by $m=3n-1$ cells and ending at the same mark, for $n\ge2$. For every system \eqref{eq:rows} there are a finite cell alphabet and rational equations on adjacent letters, independent of $n$, whose solution space on this marked interval is linearly isomorphic to $\ker M_n$.

In addition, finitely many extra start states may be supplied. Each computes a prescribed reference in $X^n\cup\{\bot\}$ in linear space from an input on a designated track. At each such start the amplitude equals the referenced coordinate. These extra states do not change the solution space.
\end{lemma}

\begin{proof}
Each cell carries a tape symbol, a tuple in a fixed finite alphabet. Its remaining symbol is $L$, $R$ or $H_s$ for a control state $s$. The allowed pairs on this latter track are
\begin{equation}\label{eq:head}
 \copyeq{mark L, mark H, LL, LH, HR, RR, R mark, H mark}
 {\markr L,\quad \markr H,\quad LL,\quad LH,\quad HR,\quad RR,
 \quad R\markr,\quad H\markr ,}
\end{equation}
where $H$ can have any control state. This forces a unique head in each gap between marks. The word in the gap has type $L^*H_sR^*$.

\paragraph{Local transitions.}
A right-moving state reads the current tape symbol and its right neighbor. It replaces $H_s R$ by $L H_{s'}$, updating the two tape symbols as prescribed. At $H_s\markr$ it processes the end and turns left. Leftward sweeps are defined in the reverse order, with a turn at $\markr H_s$. A change of control alone at an endpoint is also allowed. Every state has a specified direction, so a legal configuration has exactly one successor. In the interior the two sides of each rewrite admit exactly the same exterior neighbors under \eqref{eq:head}. For instance, the possible predecessors of $H_sR$ and $LH_{s'}$ are both $\markr,L$, and the possible successors are both $R,\markr$. At a turn the mark stays fixed. Thus an equality never joins a legal word to an illegal one.

\paragraph{Terminal cycles.}
Use the positions $1,4,\ldots,3n-2$ in the gap as the $n$ data positions. A residue class modulo three, initialized at the left end, locates them. There is a success routine that sweeps to the right and back. It keeps only the output letters at the data positions, resets all other entries and returns to the same control at the left end. The output alphabet at each position is $X$. One full sweep from that end therefore enters the unique canonical cycle for the retained word $x$. A second routine erases everything on every traversal. At its left turn a two-letter zero equation kills the amplitude. Neither routine can leave its own set of states.

\paragraph{Starts and simulation.}
For each $j$ use a left-moving state $B_j$ which seeks the mark. When at the first cell it starts a reset sweep. The sole information retained is $y\in Y^n$ on the input track at the data positions. The reset initializes a simulation of the machine for $\pi_j(y)$, including the work, clock and output tracks. The simulation sends an output word to the success routine and $\bot$ to the erasing routine. Extra start states do the same for their own input layout and reference. In particular these states need not be reachable from the other starts.

Here are implementation details that ensure termination also for arbitrary initial tape contents and arbitrary initial control states. Convert the machine to a single tape with a finite number of tracks, with input placement and output copying included in the algorithm. A constant number of virtual squares fits in each cell by the space bound. A step of this machine is a radius-one update on the old configuration, since only the old virtual head and its neighbors can change the head position. For a block of virtual squares, only the adjacent blocks can supply missing data. On a right sweep the finite control remembers the preceding old symbol and reads the current and following symbols, with the mark providing the end convention. It writes a separate new track and retains the current old symbol in the control. A return sweep copies the new track to the old. A finite flag collects halt information. On locally inconsistent data prescribe a fixed output for each missing case, making this a total deterministic update.

There is a computable constant $K$ such that the number of simulated configurations on a proper input is at most $K^m$. A halting deterministic path cannot repeat a configuration. Choose an integer radix $D_0>K+1$ and store a separate clock digit in each cell, least significant digit first. The simulation increments this clock on each right sweep, with the initial carry set at the left turn. Overflow directs the machine to erasure at the end of the traversal. This never happens on a proper input. No simulation rule otherwise writes the clock. All preparations consist of a fixed number of directed sweeps, and no simulation step goes back to preparation. Starting halfway through any sweep can corrupt a partial update but cannot avoid the next end. From the next complete simulation traversal onwards the clock advances normally or a terminal routine is entered. The same reasoning for the terminal routines shows that there are no other cycles. These rules can be extended to arbitrary positive gap lengths by sending incorrectly sized inputs to erasure after a size check.

\paragraph{The equations at the first cell.}
Let $\sigma(c)$ be the output word of the eventual success cycle of a legal configuration $c$, and set $\sigma(c)=\bot$ for erasure. In a finite directed graph with one successor per vertex this assignment is constant on each connected component of the underlying undirected graph. Indeed, the two ends of every arrow have the same eventual cycle. Conversely, two vertices with the same output reach the same canonical cycle, so are connected without regard to the arrow directions. Thus there is an explicit extension map
\begin{equation}\label{eq:extension}
 \copyeq{(J_n z)(c) = z_(sigma(c)), z_bottom = 0}
 {(J_n z)(c)=z_{\sigma(c)},\qquad z_{\bot}=0.}
\end{equation}
Its image is exactly the space left by the rewrites and the erasure equation, and restriction to one configuration on each success cycle is its left inverse. This also settles components disjoint from all correctly initialized starts. Merging two histories equates their amplitudes and introduces no path-count factor.

For each first-cell tape symbol $\tau$ impose
\begin{equation}\label{eq:input}
 \copyeq{sum_(j=1)^b c_j a(mark H_(B_j,tau) w) = 0}
 {\sum_{j=1}^b c_j\,a(\markr H_{B_j,\tau}\,w)=0}
\end{equation}
for every common exterior $w$, where $a$ denotes amplitude and the symbol $H_{B_j,\tau}$ displays both tracks. Either all words are illegal or they specify the same input $y$ for each $j$. In the latter case reset and simulation identify the left side with $(M_n z)_y$. Every input occurs, since the input letters are unrestricted. After substitution of \eqref{eq:extension}, the extra copies of an input merely repeat its row. Conversely any nonzero row value violates at least one of the local equations. No such equation is imposed at the extra starts. Restriction to the success cycles and extension by the eventual cycle are inverse linear maps, proving both assertions.
\end{proof}

A mark is essential to this description. A local test on a classical alphabet that allows arbitrarily long unmarked intervals will also allow an unmarked periodic word. We next give the quantum constraint that removes this obstruction.

\section{An elliptic constraint for the unmarked ring}\label{sec:elliptic}

We give the details of the elliptic construction of Ercan \cite[Lemma~3]{ErRing}, including the open-chain dimension and the endpoint condition used in the counting argument. A subspace is called rational if it has a basis with rational coordinates. To put a pair in a subspace means to impose its annihilating linear forms for each choice of the remaining coordinates.

\begin{lemma}\label{lem:ell}
There are a rational subspace $X_p\subset U\otimes U$, with $U=\C^4$, and a rational line $\C v(O)\subset U$ with the following properties.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=2pt]
\item The open-chain space defined by $X_p$ on $k$ letters has dimension $4k$. Pinning its first factor to $\C v(O)$ leaves a single product line.
\item On a ring of at least three letters the same pair constraints have zero common space.
\end{enumerate}
\end{lemma}

\begin{proof}
Take the smooth projective curve $E:y^2=x^3-2$ with origin $O$ at infinity and the rational point $p=(3,5)$. This point has infinite order. In fact
\[
 x(2Q)=\frac{x(Q)^4+16x(Q)}{4(x(Q)^3-2)},\qquad x(2p)=129/100.
\]
Once the $2$-adic valuation of $x(Q)$ is negative, the displayed formula reduces it by two at each doubling. These multiples cannot repeat.

Write $L=\Om_E(4O)$ and $U=H^0(L)^*$. Use the rational basis $1,x,y,x^2$ of sections. Write $v(q)$ for any nonzero representative of the evaluation line at $q$, using the last coordinate line at $O$. For $a\in E$ put
\begin{equation}\label{eq:X}
 \copyeq{X_a = span of v(q) tensor v(q+a) for q in E}
 {X_a=\Span\{v(q)\otimes v(q+a):q\in E\}.}
\end{equation}
Its annihilator is the kernel of multiplication of sections of $L$ and of the pullback of $L$ by translation by $a$. For rational $a$ the map is defined over $\Q$. For our choice of $p$, eight specified rational products suffice, as we now show. We use Riemann--Roch in genus one in the form $h^0(A)=\deg A$ and $h^1(A)=0$ for positive degree, and the identification of degree-zero divisor classes with $E$ by the group sum. In particular, line bundles of degree at least two are generated by their global sections.

\paragraph{Multiplication on the interval.}
We suppress tensor signs between bundles. If $\deg A\ge2$ and $\deg B\ge3$, the map
\[
 H^0(A)\otimes H^0(B)\longrightarrow H^0(AB)
\]
is onto. In degree two the evaluation sequence for $A$ has kernel $A^{-1}$, and $H^1(BA^{-1})=0$. For higher degree apply the result to $A(-q)$ and add a product nonvanishing at $q$. In particular $\dim X_a=8$.

For an explicit basis of $X_p$ take the eight products in \eqref{eq:X} at $q=ip$ for $0\le i\le7$. Indeed the product bundle $L\otimes(q\mapsto q+p)^*L$ has divisor class $4[O]+4[-p]$. A nonzero section vanishing at all eight distinct points would have them as its entire zero divisor. Their group sum is $28p$, whereas the bundle requires $-4p$. Since $32p\ne O$, evaluation on these eight points is injective and hence bijective. The eight points with indices $-4,\ldots,3$ have group sum $-4p$. Subtracting their divisor leaves the trivial line bundle with a one-dimensional space of sections, so those products have rank seven. This gives both an explicit rational choice and a check on the choice of samples.

Put $L_i=(q\mapsto q+ip)^*L$. We claim that the kernel of multiplication of the sections of $L_0,\ldots,L_{k-1}$ is the sum of the adjacent multiplication kernels tensored with the other factors. For two factors this is immediate. For $k\ge3$ write $B,C$ for the last two bundles and $A$ for the product of the preceding ones. Multiplying all but the last factor is onto, with kernel already accounted for by induction. The remaining kernel in $H^0(AB)\otimes H^0(C)$ is $H^0(ABM_C)$, where
\[
 0\longrightarrow M_C\longrightarrow H^0(C)\otimes\Om_E
       \longrightarrow C\longrightarrow0
\]
is the evaluation sequence. The last adjacent kernel is $H^0(BM_C)$. It therefore suffices to prove surjectivity of
\begin{equation}\label{eq:filter}
 \copyeq{H^0(A) tensor H^0(B M_C) maps onto H^0(A B M_C)}
 {H^0(A)\otimes H^0(BM_C)\longrightarrow H^0(ABM_C).}
\end{equation}

Subtracting one point $q$ from $C$ while the remaining degree is at least two gives an inclusion $M_{C(-q)}\subset M_C$ with quotient $\Om_E(-q)$. Indeed, on comparing the two evaluation sequences, the quotient is the kernel of the map from a trivial line to its fiber at $q$. Subtracting two points successively ends with the inverse of a degree-two line bundle. Thus $M_C$ has a filtration with line quotients of degrees $-2,-1,-1$. After multiplication by $B$ the degrees are $2,3,3$. Every partial bundle in this filtration, also after tensoring with $A$, has vanishing $H^1$. Multiplication by $H^0(A)$ is onto on the quotients by the preceding two-bundle argument, since $\deg A\ge4$. Lifting a section first on the quotient and then on the subbundle proves \eqref{eq:filter}.

Dualizing the claim identifies the open space with the span of
\begin{equation}\label{eq:openproduct}
 \copyeq{v(q) tensor v(q+p) tensor ... tensor v(q+(k-1)p)}
 {v(q)\otimes v(q+p)\otimes\cdots\otimes v(q+(k-1)p).}
\end{equation}
Indeed, evaluations span the dual of the space of sections of the product bundle, which has degree $4k$. For the pin at $O$, the sections of $L$ annihilated by $v(O)$ are $H^0(L(-O))$. Their products with the other sections span precisely the sections of the full product vanishing at $O$, by the same multiplication result and $\deg L(-O)=3$. The annihilator in the open space is the evaluation line at $O$ in \eqref{eq:openproduct}. The one-letter case is immediate.

\paragraph{Closing the interval.}
Contract all intermediate factors of a putative ring tensor against arbitrary covectors. In last-first order the result lies in
\[
 X_{-(k-1)p}\cap X_p.
\]
These two eight-dimensional subspaces are complementary if $k\ge3$. To see this, a linear form annihilating both corresponds to a section of $L\boxtimes L$ vanishing on the two translation graphs. Restriction to the curve $(q,b-q)$ for fixed $b\in E$ gives a section of degree eight, with divisor class represented by $4[O]+4[b]$. Its zeros include the solutions of
\[
 2q=b-p\quad\text{or}\quad 2q=b+(k-1)p.
\]
The eight points are distinct since $kp\ne O$. The sum of the four preimages of any $c$ under doubling is $2c$, as the two-torsion subgroup has sum $O$. The eight points thus have sum $4b+2(k-2)p$, different from $4b$ for $k\ge3$. A nonzero section of the restriction would have exactly those eight zeros and the wrong divisor class. Hence the restriction vanishes for every $b$. The curves cover $E\times E$, proving the assertion by dimension. All contractions are zero, so the ring tensor vanishes.
\end{proof}

Give each letter, including a mark, a factor $U$. Put each pair in $X_p$ except on an edge entering a mark, where we use $U\otimes\C v(O)$. On a marked ring each segment starting at a mark and ending just before the next mark contributes one product line. On an unmarked ring of at least three letters the entire space vanishes. This conclusion includes entangled states. The representative of a pinned product can be chosen in order from its mark, independently of how the letters will be grouped into sites.

\section{Counting each solution once on the ring}\label{sec:pack}

The physical sites will have variable numbers of letters. If $W$ is the letter space, including all the factors described below, the spin space is
\begin{equation}\label{eq:blocks}
 \copyeq{V = direct sum_(a=2)^4 W^(tensor a)}
 {V=\bigoplus_{a=2}^4 W^{\otimes a}.}
\end{equation}
At $n$ sites a choice of summands gives block lengths $a_1,\ldots,a_n$ and $k=\sum_i a_i$ letters. At first all equations preserve the block lengths and mark positions. We call these data a \emph{sector}. Each letter is a mark or a computational cell of Lemma~\ref{lem:tape}, with the factor of Lemma~\ref{lem:ell} and an independent auxiliary track. A mark has no tape or auxiliary choice.

\subsection{One mark and the correct number of cells}

On the auxiliary track allow words between successive marks of the form
\begin{equation}\label{eq:carrier}
 \copyeq{mark ell^* s r^* mark, s = h or g^(1) or g^(2)}
 {\markr\,\ell^* s\, r^*\,\markr,\qquad s\in\{h,g^{(1)},g^{(2)}\}.}
\end{equation}
This is enforced by the adjacent pairs in \eqref{eq:head} with $L,H,R$ replaced by $\ell,s,r$. Call $s$ a carrier. For each letter position $i$ put
\begin{equation}\label{eq:delta}
 \copyeq{delta_i = 3 * indicator(i first in its block) - 1, sum_(i=0)^(k-1) delta_i = 3n-k}
 {\delta_i=3\cdot\ind_{\{i\ \text{is first in its block}\}}-1,\qquad
 \sum_{i=0}^{k-1}\delta_i=3n-k.}
\end{equation}
Both the position in a block and its length are local data. For a move of a carrier to the right, the two auxiliary symbols $s\,r$ become $\ell\,s$. For $h$ the two amplitudes are equal. For $g^{(1)},g^{(2)}$ the new column of two amplitudes is the old column multiplied on the left by $R^{\delta_i}$, where $i$ is the destination and
\begin{equation}\label{eq:rotation}
 \copyeq{R = ((3,-4),(4,3))/5, e = (1,0)^T}
 {R=\frac15\begin{pmatrix}3&-4\\4&3\end{pmatrix},
 \qquad e=\begin{pmatrix}1\\0\end{pmatrix}.}
\end{equation}
This is a rational orthogonal matrix. No nonzero power fixes a nonzero vector. Otherwise its two eigenvalues would be roots of unity, making their sum $6/5$ a rational algebraic integer.

Forbid all triples $s\markr s'$ of carriers separated by a mark, following the collision argument in \cite[Section~4.2]{ShRing}. With two or more marks the carriers in two successive gaps can be moved to the right end of the first gap and the left end of the second. The moves on the carrier spaces are invertible, and every component there is zero. Thus every sector with multiple marks vanishes. The elliptic constraint removes the unmarked sector since $k\ge 2n\ge4$.

With one mark, label it $0$, and label the remaining letters $1,\ldots,k-1$ in order. The forbidden triple cannot occur. Fix all other tracks and let $h_j$ denote the amplitude with the carrier $h$ at $j$, and $g_j$ the corresponding column for the two $g$ symbols. Impose the two endpoint equations
\begin{equation}\label{eq:end}
 \copyeq{g_1 = R^(delta_1) e h_1, g_(k-1) = R^(-delta_0) e h_(k-1)}
 {g_1=R^{\delta_1} e\,h_1,\qquad
 g_{k-1}=R^{-\delta_0} e\,h_{k-1}.}
\end{equation}
A subscript on an amplitude denotes its position. Each equation uses only the mark and the adjacent cell. The moves give
\begin{equation}\label{eq:prefix}
 \copyeq{h_j = h_1, g_j = R^(delta_1 + ... + delta_j) e h_1}
 {h_j=h_1,\qquad
 g_j=R^{\delta_1+\cdots+\delta_j}e\,h_1.}
\end{equation}
The remaining condition is $(R^{3n-k}-\id)e\,h_1=0$. It leaves precisely one line if $k=3n$ and zero otherwise. With $h_1=1$ the squared norm of the auxiliary vector is $2(k-1)$, independent of the block lengths and mark position. One could instead use the scalar $2$ in place of $R$ and a single $g$ symbol to enforce the length. The orthogonal choice gives the equal norms needed in Section~\ref{sec:open}.

For fixed surviving sector the three groups of equations are on separate tensor factors. Intersecting their kernels gives the tensor product of the three solution spaces, as seen by taking bases adapted to the kernels. There is one pinned elliptic product, one auxiliary line and one copy of the marked computation on $3n-1$ cells. Hence precisely one copy of $\ker M_n$ remains in each such sector.

\subsection{Local changes of the cut}

If two consecutive blocks have lengths $a,b$, move their common cut by one letter, keeping both lengths in $\{2,3,4\}$. The concatenation in oriented order, including every background basis index, is unchanged. Identify the old and new amplitudes whenever at least one of the following tests holds.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*,itemsep=2pt]
\item All auxiliary symbols in the two blocks belong to $\{r,h,\markr\}$, counting the mark as its own auxiliary symbol.
\item The old and new first letters of the right block both have symbol $\ell$, or both have symbol $r$.
\end{enumerate}
The second test will control the open-chain dimension. These are equations between two-site coordinates, including when the ordered pair is the last site followed by the first.

\begin{lemma}\label{lem:cut}
With the normalizations in \eqref{eq:prefix} and Lemma~\ref{lem:ell}, the changes of cut identify all surviving copies by the identity in coordinates read from the mark. Every vector in the resulting space is fixed by translation.
\end{lemma}

\begin{proof}
First use the component with $h$ immediately after the mark. Its auxiliary coefficient is one and test (a) permits every cut move. This component determines the whole copy. The pinned product in marker order is identical before and after the move and has a nonzero coordinate, so the moves equate the computational tensors in that order.

For connectivity, think of $a_i-2$ as the number in a box of capacity two. There are $n$ objects in $n$ boxes. Unless all boxes contain one, a two and a zero can be chosen with only ones between them on an oriented arc. Move one excess object along the arc to the empty box. The intermediate boxes return to one, and iterating gives all block lengths three. It remains to connect the possible positions of the mark. With equal lengths, let site one take the first letter of site two, then site two take the first letter of site three, continuing until site $n$ takes the first letter of site one. Lengths remain allowed. The new beginning of site one is the old second letter of that site, while the cyclic sequence is unchanged. This shifts the origin by one letter. At $n=2$ the two moves use the two different oriented edges. Reversing the length adjustments now reaches every sector with one mark and $3n$ letters.

Conversely, extend the same computational solution to each surviving sector with the indicated normalizations. All cut equations must hold even on components other than the one used above. For $h$ the factor in \eqref{eq:prefix} is constant. For a $g$ component let $I_j$ be the letters from the first cell through the carrier, excluding the mark. Compare the very same letters before and after the move, in order from the mark even when the cut crosses the last-first edge. If $c,c'$ are the old and new starts of the right block, the change in the exponent in \eqref{eq:prefix} is
\begin{equation}\label{eq:recut}
 \copyeq{change in exponent = 3 (indicator(c_new in I_j) - indicator(c_old in I_j))}
 {\sum_{i\in I_j}(\delta'_i-\delta_i)
   =3\big(\ind_{\{c'\in I_j\}}-\ind_{\{c\in I_j\}}\big).}
\end{equation}
Under test (a) the pair can contain only $r$ and the mark, since the unique carrier is of type $g$. Neither start is in $I_j$. Under test (b) both starts are in $I_j$ or both are outside. Thus the exponent is unchanged. The other tracks are read in the same order from the mark. The total letter count, number of marks and legality of the concatenated word are unchanged, so equations with a zero sector cannot eliminate an allowed component. This proves the converse. A one-site shift merely permutes sectors and leaves the coordinates from the mark unchanged.
\end{proof}

\paragraph{Why unrestricted cuts fail.}
Take two blocks of length three, a mark at position zero and a $g$ carrier at position three. Moving the cut from three to four would replace $R^0e$ by $R^{-3}e$. Equating the two columns would force the common coefficient to vanish. Neither test permits this move on this component. The same move on the component with $h$ at position one is permitted, which is enough to identify the two copies.

\subsection{A rational two-site projector}

\begin{proof}[Proof of Theorem~\ref{thm:static}]
On each summand for a pair of block lengths, impose every letter equation whose support lies in the oriented concatenation. This includes those internal to either block. An equation involving a $g$ column means its two scalar rows. All supports have at most three consecutive letters, and no three-letter interval intersects three blocks, since each block contains at least two letters. This argument also applies at the seam, including on the two-site ring. Add the cut equations between summands. From the finite list take independent rows and stack them as a rational matrix $D_1$. The projector onto the space of forbidden directions is
\begin{equation}\label{eq:project}
 \copyeq{P = D_1^T (D_1 D_1^T)^(-1) D_1}
 {P=D_1^{\tr}(D_1D_1^{\tr})^{-1}D_1}
\end{equation}
with $P=0$ for no rows. A vector satisfies the letter and cut equations exactly when it is in the kernel on each physical pair. Lemma~\ref{lem:cut} now gives \eqref{eq:static}.

For an open chain take no marks, only $L$ and $\ell$, a fixed tape symbol and the product \eqref{eq:openproduct} on $3n$ letters. Give the same tensor to every cut into $n$ allowed lengths of this total, and zero to all other lengths. The head and carrier equations do not involve this word. The cut equations hold also under test (b). This gives a nonzero open vector, and the single-site assertion holds by convention.
\end{proof}

\section{Detection by signed path counts}\label{sec:paths}

\subsection{From a projector to a path count}

We use the closed-walk formula of Mahajan and Vinay \cite[Theorem~1]{MV}. A short derivation will make clear which parts of a walk have to be stored.

\begin{proof}[Proof of Theorem~\ref{thm:paths}, \textup{(i)} to \textup{(ii)}]
Multiply $H_n(P)$ by a fixed positive common denominator to get an integer matrix $B$ of order $N=D^n$. Two indices use $O(n)$ bits. To compute an entry, run over oriented edges, adding the local entry whenever the two exterior words agree. There are $n$ summands of bounded size, including both orientations when $n=2$. Membership in $L$ is equivalent to $\det B=0$ by \eqref{eq:H}.

Let $B_{\ge i}$ be the principal matrix on $i,\ldots,N$ and use $B_{>i}$ for the strict suffix. For $k\ge1$ let $w_{i,k}$ sum the products of matrix entries along walks of length $k$ from $i$ to $i$ with every internal vertex strictly larger than $i$. In particular $w_{i,1}=B_{ii}$. Over the ring of formal power series, the Schur complement of the strict suffix gives
\begin{equation}\label{eq:det}
 \copyeq{det(Id-z B_(>=i))/det(Id-z B_(>i)) = 1-z B_ii-z^2 B_(i,>i) (Id-z B_(>i))^(-1) B_(>i,i) = 1-sum_(k>=1) w_(i,k) z^k}
 {\frac{\det(\id-zB_{\ge i})}{\det(\id-zB_{>i})}
  =1-zB_{ii}-z^2 B_{i,>i}(\id-zB_{>i})^{-1}B_{>i,i}
  =1-\sum_{k\ge1}w_{i,k}z^k .}
\end{equation}
The last equality expands the inverse geometrically. The ratios telescope, taking the empty determinant as one. Their product has coefficient $(-1)^N\det B$ at degree $N$.

Process the indices $i$ in increasing order. For each $i$ choose no walk or choose one positive length up to the remaining budget and generate the corresponding walk one vertex at a time. Start with sign $(-1)^N$, reverse it for each selected walk, and for an entry $b$ branch into $|b|$ copies with the additional sign of $b$. Zero entries, illegal choices and unused final length give zero output. Every bounded choice is made with fixed-width binary strings, giving one code per allowed choice and zero on surplus codes. The sign, head, current and next vertex, and length counters take $O(n)$ bits. No weight product or set of visited vertices is stored. The machine halts on every branch and has signed count $\det B$.
\end{proof}

\subsection{From cancellation to a single line}

\begin{proof}[Proof of Theorem~\ref{thm:paths}, \textup{(ii)} to \textup{(iii)}]
A reachable branch cannot repeat a configuration, since the intervening choices could then be repeated forever. The configuration bound gives an integer $T=2^{an}$ exceeding the length of every branch, for a fixed sufficiently large $a$. Use one variable $u_0$ and variables $v_{q,l}$ for configurations $q$ and $0\le l\le T$. Give each terminal configuration with output $\sigma(q)$ the equation $v_{q,l}=\sigma(q)u_0$. For each nonterminal configuration use
\begin{equation}\label{eq:layer}
 \copyeq{v_(q,l) = sum_(q -> q prime) v_(q prime,l+1) for l < T, v_(q,T) = 0}
 {v_{q,l}=\sum_{q\longrightarrow q'}v_{q',l+1}\quad(l<T),
 \qquad v_{q,T}=0 ,}
\end{equation}
with one summand per transition, including repeated successors. Use zero for invalid encodings and transitions leaving the prescribed work space. Such transitions cannot occur on a proper branch.

Backward substitution, also on unreachable configurations, determines all variables from $u_0$. At the initial configuration we get $v_{q_0,0}=G(n)u_0$. Append the single equation $v_{q_0,0}=0$. The nullity is now exactly one if $G(n)=0$ and zero otherwise. Indices for times and configurations take $O(n)$ bits and the number of successors is bounded by the finite transition table. With the padding convention of Definition~\ref{def:matrix} these are uniform linear systems. Theorem~\ref{thm:static} proves (iii), which implies (i).
\end{proof}

In particular, the transformation from a given projector to a realization by lines is effective without evaluating a single nontrivial nullity. It changes the local space and makes no choice of a vector in the original kernel.

\begin{corollary}\label{cor:all}
When the local dimension is part of the input, admissibility of every length is co-computably enumerable complete, even on the promise that every open chain has a zero-energy state and every ring kernel has dimension at most one with trivial translation action.
\end{corollary}

\begin{proof}
A failed length is found by enumeration and rational elimination. For the reverse reduction simulate a given machine on blank input for $n$ steps and output one if it has halted by then, zero otherwise. Theorem~\ref{thm:paths} gives exactly the lengths preceding halting, restricted to $n\ge2$. The all-length condition is equivalent to nonhalting.
\end{proof}

This refines the variable-dimension all-length obstruction of \cite[Theorem~2]{ErRing} by controlling the whole sequence and excluding excess multiplicity. For comparison, fix $D$ and take the entries of a two-site matrix as indeterminates. The ideal generated by $\det H_n$ over all $n\ge2$ is generated by a finite subcollection, by the Hilbert basis theorem. Hence a finite list of lengths tests the all-length property at that dimension, as in the algebraic finiteness argument of \cite{ShDec}. Corollary~\ref{cor:all} prevents a computable bound on these test lengths as a function of dimension. A cutoff for existence at \emph{some} length is a different question, already ruled out at fixed dimension by \cite{ErRing,ShRing}.

\section{One moving forbidden direction}\label{sec:move}

We prove Theorem~\ref{thm:pencil}. Necessity of \eqref{eq:tail} follows by writing the local equations as for Theorem~\ref{thm:static} and clearing $1+t^2$, which has no real zero. First we analyze the length for which the two sites exhaust the ring.

\subsection{The two-site restriction}

Let $S=\ker P_*$ and $E_\pm=S\cap\ker(F\mp\id)$. The space $S\cap FS$ is invariant under $F$ and equals $E_+\oplus E_-$. On this space orthogonality to $u-tv$ and to $F(u-tv)$ is equivalent, by addition and subtraction, to the two independent conditions
\begin{equation}\label{eq:flip}
 \copyeq{<u-tv,psi_+> = 0, <u-tv,psi_-> = 0, psi_+ in E_+, psi_- in E_-}
 {\langle u-tv,\psi_+\rangle=0,\qquad
 \langle u-tv,\psi_-\rangle=0,\qquad \psi_\pm\in E_\pm.}
\end{equation}
Use the inner product linear in the second argument. In a rational basis of either space the functional is a row of affine functions with rational coefficients. An identically zero row imposes no restriction. Otherwise it has rank one except possibly at a single rational number, where the rank drops by one. Adding the two nullities gives \eqref{eq:short}. The two rows can vanish at the same parameter. For example, the exceptional contribution of one sign is one even if $\dim E_\pm$ is large. A rank drop of two at a single point requires one contribution from each sign.

\subsection{A fixed system with two distinguished local coordinates}

Given \eqref{eq:tail}, choose $d\ge1$ at least the largest degree of a nonzero row coefficient. Replace each variable $z_x$ by $z_{x,0},\ldots,z_{x,d}$. In the fixed equations replace $t^k z_x$ by $z_{x,k}$ after expanding each coefficient, and use zero for a missing reference. The outstanding conditions are
\begin{equation}\label{eq:pairs}
 \copyeq{A_alpha = t B_alpha, (A_alpha,B_alpha) = (z_(x,k+1),z_(x,k)), alpha = (x,k), 0 <= k < d}
 {A_\alpha=t B_\alpha,\qquad
 (A_\alpha,B_\alpha)=(z_{x,k+1},z_{x,k}),\quad
 \alpha=(x,k),\quad 0\le k<d .}
\end{equation}
All new variables are uniquely determined by the zeroth ones once these conditions hold. The fixed system forces unused columns to zero. At $n=2$ let the fixed system force every column to zero, before any moving equation is imposed.

Apply the construction of Theorem~\ref{thm:static} to the fixed equations. In Lemma~\ref{lem:tape} include two extra start states $U_1,U_2$ that obtain the variable names for $A_\alpha,B_\alpha$, respectively. Invalid indices return $\bot$ for both. A dedicated input track records $\alpha$ in $n$ letters starting at cell six. This fits since $n+5\le3n-1$ for $n\ge3$. Reset may keep the entire suffix of this track, count the cells, and then use just the specified part. Both starts ignore the first five tape symbols and return $\bot$ at length two. Denote the resulting fixed projector by $P_0$, its allowed pair space by $S_0$, and its site space by $V_0$.

Choose two standard two-site basis vectors $b_1,b_2$ as follows.
\begin{itemize}[leftmargin=*,itemsep=2pt]
\item Both blocks have length three. The first of the six letters is a mark. The other five have auxiliary symbols $h,r,r,r,r$.
\item The first cell carries the head in state $U_i$ for $b_i$, and the next four have type $R$. The tape entries are the same fixed entries in the two vectors.
\item Choose the same background coordinates in both, with nonzero coefficient in the first six factors of the pinned product \eqref{eq:openproduct} at $q=O$.
\end{itemize}
All six factors of that product are independent of the length. The first site of the pair can be any site on the ring.

For any vector $\psi$ in the fixed ring kernel and any exterior basis word $w$, denote its two entries at the chosen pair by $\psi_{b_i,w}$. We have
\begin{equation}\label{eq:read}
 \copyeq{(psi_(b_1,w),psi_(b_2,w)) = gamma_w (A_(alpha(w)),B_(alpha(w)))}
 {(\psi_{b_1,w},\psi_{b_2,w})=\gamma_w(A_{\alpha(w)},B_{\alpha(w)}).}
\end{equation}
Indeed, the legality tests are the same for the two states. If either word is excluded by the sector or the syntax, both entries vanish. Otherwise the pinned and auxiliary coefficients are common, the start states use the same input, and Lemma~\ref{lem:tape} gives the two referenced values. The identifications in Lemma~\ref{lem:cut} are the identity in these coordinates. Conversely every $\alpha$ occurs with $\gamma_w\ne0$. Take all blocks of length three, all other cells of type $R$ with auxiliary symbol $r$, insert the chosen input, and take nonzero coordinates in the remaining product factors. Consequently the single functional defined by $b_1-tb_2$ on all pairs imposes exactly \eqref{eq:pairs}. The coefficients $\gamma_w$ need not be known to the local interaction. Each fixed exterior gives its own equation, so different indices cannot cancel in the moving constraint. At $n=3$ there are exactly three spare cells, which already suffice. At $n=2$ we use no such indexing.

\subsection{Rational normalization without changing the parameter}

The vectors defining the functional need not belong to the allowed space. Also, orthogonalizing their restrictions within that space could change the meaning of $t$. The following completion avoids both difficulties.

\begin{lemma}\label{lem:completion}
Let $S\subset V'\otimes V'$ be any rational allowed space and let $a_1,a_2$ be rational two-site vectors. After a finite enlargement of $V'$ there is a rational allowed space $S'$ and a rational orthonormal pair $u,v\in S'$ such that the fixed ring kernels are unchanged at every length from two onwards. On the old allowed space the two functionals of $u,v$ are the functionals of $a_1,a_2$ multiplied by the same positive constant. The fixed open-chain spaces are unchanged at lengths at least three.
\end{lemma}

\begin{proof}
Let $Q$ be the orthogonal projector onto $S$. It is rational by \eqref{eq:project} applied to the complementary equations. Let $G$ be the Gram matrix of $Qa_1,Qa_2$. Choose a positive rational $\lambda$ with $\lambda^2\operatorname{Tr}G<1$. Then $\id_2-\lambda^2 G$ is positive definite and rational. It is a Gram matrix of two rational columns of some common height $l$. Indeed rational symmetric elimination gives a diagonal form with positive rational entries. Each positive rational $a/b$ with positive integer numerator and denominator is the sum of $ab$ copies of $(1/b)^2$. Transforming the resulting orthogonal columns back gives the desired factorization.

Use distinct new site letters $a,b'_1,\ldots,b'_l$ and let $J$ send the standard basis of $\C^l$ to $a\otimes b'_i$. Set $S'=S\oplus\im J$. If $d_1,d_2$ are the two columns, set
\[
 u=\lambda Qa_1+Jd_1,\qquad v=\lambda Qa_2+Jd_2.
\]
The Gram identity proves orthonormality. On $S$ the $J$-terms vanish against every vector and $Q$ restricts to the identity. Hence on that space the row for $u-tv$ equals $\lambda$ times the row for $a_1-ta_2$, for every $t$ with precisely the original scale of the parameter. On a ring a component with a new letter is impossible, since $a$ has no predecessor and each $b'_i$ has no successor. On an open chain the edge carrying a new pair would have to be both the first and the last, which requires length two. These statements follow by decomposing each site into old and new letter spaces, so cancellation between different letter types cannot evade the exclusions.
\end{proof}

When $a_1,a_2$ are already orthonormal one can take $\lambda=1$ and use $d_i=(\id-Q)a_i$ in a copy of the original pair space. In particular the two basis vectors in \eqref{eq:read} could be completed this way if length two were required to have no state.

\subsection{Independent realization at length two}

To add the constant $b_0$ in \eqref{eq:short}, take $b_0$ disjoint two-dimensional site summands, each with orthonormal basis $f_0,f_1$, and allow only the line of $f_0\otimes f_0+f_1\otimes f_1$ on that summand. Use another separate summand for each $r_i$. For the first exceptional summand take the same symmetric tensor $w_1$ and for the second take $w_2=f_0\otimes f_1-f_1\otimes f_0$. Here the basis labels refer to their own summands. The enlarged fixed space $S$ is the direct sum of $S_0$ and these lines. Mixed pairs are forbidden.

Each new line is generated by a tensor of Schmidt rank two. Thus it has no extension to three consecutive sites with both pairs in the line. In fact a nonzero vector in the intersection would be $w\otimes x=y\otimes w$. Its Schmidt rank across the first cut would be two on the left and one on the right. For longer chains contract outside three consecutive sites. Decomposition into site summands excludes all mixed words, so every fixed ring or open space at lengths at least three remains unchanged.

Now take as the two functionals the vectors
\begin{equation}\label{eq:attach}
 \copyeq{a_1 = b_1 + sum_(i=1)^h r_i w_i, a_2 = b_2 + sum_(i=1)^h w_i}
 {a_1=b_1+\sum_{i=1}^h r_i w_i,\qquad
 a_2=b_2+\sum_{i=1}^h w_i .}
\end{equation}
Apply Lemma~\ref{lem:completion} and take $P_*$ to be the orthogonal projector onto $(S')^\perp$. On every fixed-kernel vector each slice at the tested pair, with its exterior held fixed, belongs to $S$ by Lemma~\ref{lem:completion}. At lengths at least three the extra lines cannot occur, so each such slice in fact belongs to $S_0$. The old functional on that slice gives precisely \eqref{eq:read} and hence \eqref{eq:pairs}. The unmarked open vector in Section~\ref{sec:pack} has no component at either marked basis word, so it survives also at length two. On the two-site ring the old fixed space is zero. The functional defined by \eqref{eq:attach} and its reverse separate the two signs in \eqref{eq:flip}, imposing $(r_i-t)\langle w_i,\psi\rangle=0$ independently on the exceptional lines. The constant lines are untouched. This proves sufficiency and completes Theorem~\ref{thm:pencil}.

\subsection{One line for each admissible pair of length and parameter}

There is a uniform analogue of Theorem~\ref{thm:paths} that keeps the same real parameter on every input. Give each transition of a halting nondeterministic linear-space machine a weight in $\Q[t]$ from a fixed finite list. The machine on $1^n$ is independent of $t$. Let $G_n(t)$ be the sum over paths of the product of their weights times their terminal sign, with zero outputs allowed.

\begin{corollary}\label{cor:weighted}
From length three onwards the possible sets of admissible pairs $(n,t)$ for \eqref{eq:pencil} are exactly the zero sets of these polynomial path sums. Any one such set can be realized with a unique translation-invariant zero-energy line at every admissible pair. At length two an empty set, the whole line, or up to two rational points can be prescribed independently, still with multiplicity at most one.
\end{corollary}

\begin{proof}
Apply \eqref{eq:det} over $\Q[t]$ to $(1+t^2)H_n(P(t))$. Instead of forming a polynomial matrix entry on the tape, choose the oriented edge contributing to it and use the corresponding local polynomial as a transition weight, or zero for a mismatched exterior. Summation over this extra choice produces exactly the matrix entry. All other choices and signs are as before. The resulting sum is the determinant. Conversely weight each successor term of \eqref{eq:layer} by its transition polynomial. Backward substitution now gives $G_n(t)u_0=0$ as the sole restriction on $u_0$. Theorem~\ref{thm:pencil} realizes these equations and the independent choices at length two.
\end{proof}

In particular the same admissible pairs can be realized by lines without computing the roots of any determinant. At length two, if there are two distinct isolated parameters, the two lines necessarily have opposite exchange signs by \eqref{eq:flip}. Thus the conclusion that translation fixes each vector cannot in general be extended to length two. A line of exchange sign $-1$ is preserved as a subspace but is not fixed pointwise.

\section{Simultaneous control of the four parameter sets}\label{sec:sets}

\subsection{Necessity}

For a family \eqref{eq:pencil} form the computable polynomial
\begin{equation}\label{eq:q}
 \copyeq{q_n(t) = det((1+t^2) H_n(P(t))) in Q[t]}
 {q_n(t)=\det\big((1+t^2) H_n(P(t))\big)\in\Q[t].}
\end{equation}
Since $1+t^2$ is positive on the real axis, $Z_n$ is the real zero set of $q_n$. Either $q_n$ vanishes identically or this set contains finitely many complete classes of real algebraic conjugates. For $p\in\cP$, all of its real roots belong to $Z_n$ if and only if $p$ divides $q_n$, with divisibility of zero always true. This is a computable predicate in $p,n$. The quantifiers defining $U,I,C$ give the three stated upper bounds. If $A$ is proper, some $q_n$ is nonzero, making $A$ a union of finitely many complete classes. This finiteness does not require an algorithm for finding a final intersection.

If a transcendental parameter belongs to any of the four sets, the polynomials at every length witnessing its membership must vanish identically. The same lengths then witness membership of every real parameter in that set. This proves necessity in Theorem~\ref{thm:four}.

\subsection{A choice of factors at each stage}

Suppose the table and \eqref{eq:inclusion} hold. For each row designated $\R$ use all of $\cP$ as its set of polynomials when selecting factors. We will separately put in lengths at which all real parameters work. If $A=\R$, use the zero polynomial at every length. For the rest of the argument $E_A$ is a fixed finite set. We take that finite list and the predicates for the other proper sets as data. No extraction of $E_A$ from an arbitrary interaction is used.

We first construct finite lists $D_s\subset\cP$ at stages $s=1,2,\ldots$. Their union, infinite-occurrence set and eventual-membership set will be $E_U,E_I,E_C$, respectively. Each list will contain $E_A$. Use a computable repetition-free enumeration of $\cP$. For example, test primitive integer polynomials in order of increasing description length, using rational factorization and real-root counting. A root bound and the divisors of the leading coefficient give a finite coefficient search for proper factors, and a Sturm sequence tests for real roots. Count the steps of this enumeration, with at most one output character per step, using a dense binary coefficient encoding with delimiters.

Once the description of $p$ is complete, start three computations for it. At each subsequent stage advance each computation by one step.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=2pt]
\item The first gives a single signal on finding a witness for $p\in E_U$, and none if there is no witness.
\item The second signals infinitely often exactly when $p\in E_I$.
\item The third signals infinitely often exactly when $p\notin E_C$.
\end{enumerate}
For the last two computations write the respective predicate as $\forall i\,\exists j\,R(p,i,j)$ with $R$ computable. When the row for $I$ or $C$ is $\R$, the corresponding predicate is constant true or constant false, respectively. For successive $i$ search the natural numbers for a witness, signal once upon finding it, and pass to $i+1$. A false predicate stalls at the first unsuccessful search.

Before its first signal of type (i), the bit for $p$ is zero. At that signal it is set to one for the current stage regardless of the other signals. At each later stage apply the following rule to the preceding bit.
\begin{center}
\begin{tabular}{@{}cll@{}}
\toprule
Previous bit & Condition for a change & New bit on a change\\
\midrule
$0$ & Signal of type (ii) & $1$\\
$1$ & Signal of type (iii) & $0$\\
\bottomrule
\end{tabular}
\end{center}
Otherwise keep the preceding bit. No signals are saved. Let $D_s$ contain the polynomials with bit one together with $E_A$.

\begin{lemma}\label{lem:signal}
The lists $D_s$ have the stated three membership sets. One can compute $D_s$ in space $O(s+1)$, with total output length $O(s+1)$.
\end{lemma}

\begin{proof}
A polynomial outside $E_U$ is never selected. A member of $E_U\sm E_I$ appears at least once, has only finitely many type (ii) signals and infinitely many of type (iii), and is eventually absent. For $p\in E_I\sm E_C$ both kinds of signals recur infinitely often. Neither a constant zero tail nor a constant one tail is possible. For $p\in E_C$ the type (iii) signals end, and the bit is eventually one because type (ii) signals continue. Inclusion of $E_A$ does not alter these conclusions.

To compute stage $s$, simulate the first $s$ steps of the enumeration. Keep the printed string and recompute the completion time of one description at a time by replaying the enumeration. For one completed polynomial at a time, simulate its three machines up to the appropriate stage and recover its bit. Their work tapes have length $O(s+1)$ and are reused. The selected descriptions occupy at most the printed length plus a constant for $E_A$. This proves both bounds.
\end{proof}

\subsection{From the stages to a single family}

Use a scalar polynomial $F_n$ at each length. Reserve length three for
\begin{equation}\label{eq:F3}
 \copyeq{F_3(t) = product_(p in E_A) p(t)}
 {F_3(t)=\prod_{p\in E_A}p(t),}
\end{equation}
taking the empty product to be one. For lengths from four onwards use the first applicable rule in the following list.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=2pt]
\item If $C=\R$, set $F_n=0$ at every such length.
\item If $I=\R$ and $C\ne\R$, set $F_n=0$ at even lengths and call the odd lengths ordinary.
\item If $U=\R$ and $I\ne\R$, set $F_4=0$ and call all later lengths ordinary.
\item Otherwise all lengths from four onwards are ordinary.
\end{enumerate}
At the $j$th ordinary length, starting with $j=1$, set
\begin{equation}\label{eq:stage}
 \copyeq{s = 1 + floor(log_2 j), F_n(t) = product_(p in D_s) p(t)}
 {s=1+\lfloor\log_2 j\rfloor,\qquad F_n(t)=\prod_{p\in D_s}p(t).}
\end{equation}
Whenever ordinary lengths are used, each stage occurs a positive finite number of times and none is skipped. The three membership properties therefore persist. Length three gives exactly $A$ in the intersection, while the zero polynomials supply precisely the required occurrences for transcendental parameters. For instance, in case (ii) eventual membership is tested on the ordinary odd lengths even though every parameter occurs infinitely often. This accounts for all the possibilities in the table.

It remains to impose $F_n(t)z=0$ without putting an unbounded list of coefficients into the interaction. Begin with $w=z$. To multiply the current value $w$ by a factor with coefficients $a_k$, keep $w$ fixed, start with $b=0$ and use successive assignments
\begin{equation}\label{eq:Horner}
 \copyeq{b_new = t b + a_k w}
 {b_{\rm new}=t b+a_k w}
\end{equation}
in descending order of $k$. Construct $a_k w$ by doubling and adding $w$ according to the bits of $|a_k|$, and negate if necessary. Each assignment defines a fresh variable by a bounded-width linear equation with coefficients from a fixed finite list in $\Q[t]$. The last $b$ becomes the next $w$. Finally set $w=0$. Use $z=0$ for the empty product and leave $z$ free when $F_n$ is identically zero. In each case the auxiliary variables are uniquely determined and there is just one free coordinate if $F_n(t)=0$, none otherwise.

The ordinary index $j$ is computable from $n$ in logarithmic space. By \eqref{eq:stage} and Lemma~\ref{lem:signal} the descriptions of all selected factors use $O(\log(n+1))$ bits. The dense encoding bounds the number of assignments by a constant times the total description length plus one. Given a row, recompute the list and count through its assignments to obtain its references. This uses logarithmic work space and indices of $O(\log(n+1))$ bits, including the exceptional cases. Theorem~\ref{thm:pencil} proves simultaneous realization with the stated ring dimensions. The stronger open-chain and entropy assertions are proved in Section~\ref{sec:open}.

\begin{corollary}[Including the two-site ring]\label{cor:two}
With the quantifiers in \eqref{eq:four} starting at two, the table and inclusions in Theorem~\ref{thm:four} remain necessary and sufficient with the following addition. If $U$ is proper, $A$ must consist of at most two rational numbers.
\end{corollary}

\begin{proof}
If $U$ is proper then $Z_2$ is proper, so \eqref{eq:short} gives the restriction. Conversely realize the given quadruple from three onwards. For proper $U$ choose $Z_2=A$ using one exceptional line for each point, and for $U=\R$ choose $Z_2=\R$ using a single constant line. These choices leave all four sets unchanged. The extra summands have no extension to three sites, so the open bound persists after increasing its constant at the two shortest lengths.
\end{proof}

\subsection{Consequences for a fixed local dimension}

\begin{corollary}\label{cor:complete}
For a single family \eqref{eq:pencil}, membership of a nonnegative integer parameter in $U,I,C$ can be simultaneously $\Sigma^0_1$-complete, $\Pi^0_2$-complete and $\Sigma^0_2$-complete, respectively, under computable many-one reductions. The family can satisfy all the bounds of Theorem~\ref{thm:four}.
\end{corollary}

\begin{proof}
Let $\mathsf H$ be the indices of machines halting on blank input and $\mathsf T$ the indices of machines halting on every natural-number input. Prescribe $A=\varnothing$ and use only the linear factors for the following integers.
\begin{center}
\begin{tabular}{@{}llll@{}}
\toprule
Parameter & In $U$ & In $I$ & In $C$\\
\midrule
$3e$ & $e\in\mathsf H$ & never & never\\
$3e+1$ & always & $e\in\mathsf T$ & never\\
$3e+2$ & always & always & $\copyeq{e not in T}{e\notin\mathsf T}$\\
\bottomrule
\end{tabular}
\end{center}
The sets satisfy the table and inclusions. A search for a witness reduces any computably enumerable test to $\mathsf H$. A program that on input $i$ searches for $j$ with $R(e,i,j)$ reduces a $\Pi^0_2$ test to $\mathsf T$. Complementing gives the third hardness statement. The upper bounds follow from \eqref{eq:q}.
\end{proof}

Padding each program with unreachable states makes its index arbitrarily large in a standard effective coding. The three hardness statements thus persist in every neighborhood of the limiting projector $P_*+vv^{\tr}$. Here the input is the exact integer specifying the interaction. In another example take $E_U=E_I=E_C=\cP$ and $E_A=\varnothing$, with all three sets of parameters specified as root sets. Each real algebraic number then gives a unique zero-energy line at every sufficiently large length, and no transcendental number gives a state at any length. These are statements about exact parameters, with no finite-precision promise.

The existential part alone is closely related to \cite[Theorem~1]{ErRing}. There the same construction also permits arbitrarily large witnessing lengths upon acceptance. Here the three quantifiers can have different completeness levels for the same one-parameter family. Ercan obtains a product basis and a polynomial open-space bound in his construction. The next section proves the polynomial bound in the present setting, where the unique periodic states can instead have increasing Schmidt rank.

\section{Open chains and entanglement}\label{sec:open}

For arbitrary systems in Definition~\ref{def:matrix} the unrestricted tape alphabet in Section~\ref{sec:tape} can produce exponentially many open words. The systems used in Section~\ref{sec:sets} require a smaller amount of memory. We exploit this distinction without changing any of the four quantifiers.

\begin{proposition}\label{prop:log}
Suppose that before padding in Definition~\ref{def:matrix} the rows and columns of a polynomial system have binary indices of length $O(\log(n+1))$. Assume that validity of an index and the references are computable in deterministic logarithmic space on $1^n$ and the index. The realization in Theorem~\ref{thm:pencil} can then be chosen to satisfy \eqref{eq:open}. For each nonzero ring space from length three onwards, every unit vector in that space satisfies \eqref{eq:ent}.
\end{proposition}

Here it matters that we compile the short indices directly. Using a full word in $X^n$ and setting its unused coordinates to zero would control the ring solutions but leave exponentially many possible words on an interval without a mark. We give the details of a different implementation of Lemma~\ref{lem:tape} before counting the open states.

\subsection{Representation of a work tape by positions}

Let a full gap have $m=3n-1$ cells. In addition to the computational head and the auxiliary carrier, use a constant number of independent tracks with symbols of the form
\begin{equation}\label{eq:digits}
 \copyeq{mark l^* c r^* mark}
 {\markr\, l^* c\, r^*\,\markr .}
\end{equation}
The symbols refer to this digit track alone. The position of $c$, minus one, stores a digit of radix $m$. A fixed number of such digits suffices for a counter of any prescribed polynomial size. No unrestricted tape symbol is retained. Finite registers are part of the state of the unique computational head. The legality of each track is enforced by the adjacent pairs in \eqref{eq:head}.

A right sweep increments a nonmaximal digit by replacing $cr$ with $lc$ once and remembering in the control that the move was made. A left sweep decrements by the reverse move. The two pairs have the same allowed exterior symbols. The endpoint tests for zero and maximum inspect $c$ next to a mark. Sweeping left through all occurrences of $lc$ as they are formed, replacing each by $cr$, resets a digit to zero. The opposite sweep sets it to the maximum. Each primitive operation therefore consists of a bounded number of sweeps. This includes increment or decrement of a fixed tuple with carries and borrows. A transition that moves the head and updates a digit at the same pair preserves exterior legality on both tracks.

Here is a direct simulation of the stated space bound. First obtain $m$ in a counter by moving one digit to its maximum, transferring its value a unit at a time to a multiple-digit counter, and adding one. This also gives $n$ by division of $m+1$ by three. A logarithmic work tape is represented by two stacks and a current symbol. Encode each stack as a fixed-base integer of polynomial size with nonzero digits for the tape symbols, using zero for the empty stack. Push and pop use multiplication by a fixed base and addition, or division with remainder by that base. For multiplication, transfer one counter to a temporary counter, adding the fixed base per unit. For division, count complete groups during the transfer and keep the bounded remainder in the control. Input and output indices and the unary input position also fit in polynomially bounded counters. Thus each log-space reference algorithm can be run using just increments, decrements and tests, with a constant number of digit tracks. When a primitive operation would be undefined on an arbitrary tuple, one can direct that case to erasure. The loops for transfers and initialization of the length are inside the clocked computation.

\paragraph{Totality on the enlarged configuration space.}
The start reset preserves the designated input digits and resets the rest, including the clock, in a fixed number of sweeps. At the beginnings of the elementary instructions, with the head returned to the left, there are at most $K m^a$ settings of control and nonclock digits for some fixed $K,a$. Proper computations halt, so none repeats. Choose a fixed number $b$ of separate clock digits with $m^b>K m^a+1$ for $m\ge5$. After every elementary instruction advance the clock once, sending overflow to erasure. A clock update itself requires only a bounded number of sweeps. From any partial instruction, including a partial clock update, the control either leaves the simulation or reaches a fresh instruction boundary in a bounded number of sweeps. Thereafter the clock cannot be reset inside the simulation. The success routine preserves the raw output tuple and resets every other digit. Thus the terminal-cycle argument of Lemma~\ref{lem:tape} applies unchanged.

\paragraph{Index ranges.}
At an ordinary start every raw row tuple is legal. For each digit, a center at the first cell or a later center is allowed, and the choice of start state does not change the digit. Equations at the mark are imposed for all such first-cell symbols, as in \eqref{eq:input}. Reserve enough row digits to enumerate all original equations as well as one zero equation for each invalid raw output tuple. The number of output digits was chosen first, so this addition does not enlarge the output space. Surplus row tuples give zero rows. Unused output tuples are thereby killed even if they have a terminal cycle. At the two special starts used in \eqref{eq:read} choose the $c$ positions of the designated input digits among cells six through $m$. Each such digit has $m-5=3n-6\ge n$ choices for $n\ge3$, so a fixed number covers every polynomially bounded pair index. All five initial cells have symbol $l$ on these input tracks. On the other digit tracks choose the same extendible prefix in both basis vectors, for instance the one encoding zero. Missing indices give zero in both components. This supplies the common local entries and all the exterior witnesses required for \eqref{eq:read}. Raw inputs outside the chosen range are assigned a total rule as well. At length two the fixed computation kills every output.

\subsection{Counting the cuts on an open chain}

There are no additional pair summands from Section~\ref{sec:move} on an open chain of length at least three. Work with the original alphabet and first fix the total number $k$ of letters. Three or more marks leave two complete consecutive gaps. The collision argument at their common mark forces zero, independent of the endpoints. There are therefore at most two marks and at most three unmarked intervals, possibly incomplete at the ends. On each such interval every digit track, head track and auxiliary track has at most one distinguished position, with constant symbols on each side. A track with no distinguished position is constant there. There are polynomially many discrete words in $k$ after forgetting the cuts. For each one, cutting the background just before marks leaves at most three open pieces. By Lemma~\ref{lem:ell} their total tensor space has dimension at most $(4k)^3$ before pinning. The remaining task is to control how many copies of this space the block divisions can produce.

\begin{lemma}\label{lem:openCuts}
Fix an ordered word of length $k$. Partition its positions into maximal runs of the same auxiliary symbol $\ell$ or $r$, and singleton intervals at all other positions. If there are $q$ intervals, the cuts into $n$ blocks of lengths two through four form at most $(n+1)^q$ classes under test \textup{(b)} of Section~\ref{sec:pack}.
\end{lemma}

\begin{proof}
Number the letters from zero and let $c_i$ for $1\le i<n$ be the first position of block $i+1$. With $c_0=0,c_n=k$ the inequalities are
\begin{equation}\label{eq:diff}
 \copyeq{2 <= c_i - c_(i-1) <= 4 for 1 <= i <= n}
 {2\le c_i-c_{i-1}\le4\qquad (1\le i\le n).}
\end{equation}
Fix the number of internal cuts in each of the $q$ intervals. This prescribes an interval for each coordinate $c_i$. The coordinatewise minimum of any two feasible vectors remains feasible, since both the lower and upper difference bounds are preserved by minimum. It suffices to connect $c\le d$ by increasing one coordinate at a time.

Whenever $c_i<d_i$, there is room to increase within its prescribed interval. If the move is blocked on the left, $c_i-c_{i-1}=4$ forces $c_{i-1}<d_{i-1}$. If it is blocked on the right, $c_{i+1}-c_i=2$ forces $c_{i+1}<d_{i+1}$. Follow a blocking neighbor as long as necessary. The endpoints cannot be reached and a cycle on this path would require the same difference to be both two and four. Some deficient coordinate can therefore be increased. Each move stays in a nonsingleton run, so it is allowed under test (b). The sum of the deficiencies decreases to zero. Counting the possible numbers of cuts per interval proves the bound.
\end{proof}

Here $q$ is bounded by a constant because at most three intervals of cells remain and each has at most one carrier. Along each cut class the background coordinates are transported in their original order. One copy of the background per class therefore bounds the dimension, even after imposing all remaining equations. Summing the polynomial bounds over $2n\le k\le4n$ proves the upper bound in \eqref{eq:open}. The unmarked vector from Section~\ref{sec:pack}, with all digit tracks constantly $l$, proves the lower bound. Enlarging $B$ covers the first two lengths uniformly.

\subsection{The distribution at an interval cut}

We first use only the cut construction. The calculation up to the lower entropy bound applies to the realization in Theorem~\ref{thm:static} for $n\ge2$ and to the one in Theorem~\ref{thm:pencil} for $n\ge3$, with either type of tape. Consider any unit vector in the resulting nonzero ring space. For each length vector with sum $3n$ there are $3n$ possible mark positions. The squared norm in each of these sectors is the same. Indeed the computation and pinned product are identical in mark order, and \eqref{eq:prefix} has squared norm $2(3n-1)$ in each sector. The moving equation simply restricts the common computational vector. This argument does not require its individual tape amplitudes to have equal moduli.

Write $T_l(s)=[x^s](x^{-1}+1+x)^l$ and $T_l=T_l(0)$. The length vectors are uniformly distributed over $T_n$ choices. In an interval of $j\le n/2$ sites let $3j+s$ be the number of letters. The complementary interval has $3(n-j)-s$ letters. Different $s$ are orthogonal on both sides by \eqref{eq:blocks}, so the reduced state is block diagonal with weights
\begin{equation}\label{eq:p}
 \copyeq{p_s = T_j(s) T_(n-j)(-s) / T_n(0), -j <= s <= j}
 {p_s=\frac{T_j(s)T_{n-j}(-s)}{T_n(0)},\qquad -j\le s\le j.}
\end{equation}
All are positive, proving the rank lower bound.

The coefficients $T_l(s)$ are symmetric and nonincreasing in $|s|$ by convolution with $(1,1,1)$. There are absolute constants $c_1,c_2>0$ with
\begin{equation}\label{eq:tri}
 \copyeq{c_1 3^l/sqrt(l+1) <= T_l <= c_2 3^l/sqrt(l+1)}
 {c_1\frac{3^l}{\sqrt{l+1}}\le T_l\le c_2\frac{3^l}{\sqrt{l+1}}.}
\end{equation}
For the lower bound apply Chebyshev's inequality to the sum of $l$ independent uniform variables on $\{-1,0,1\}$. Its variance is $2l/3$, so an interval of $O(\sqrt{l+1})$ integers contains a fixed positive mass, and zero has maximal probability. For the upper bound use Fourier inversion. On $[-\pi,\pi]$ the modulus of $(1+2\cos x)/3$ is bounded by $\exp(-c x^2)$ for some $c>0$, by Taylor expansion at zero and compactness away from zero. Integrating its $l$th power gives the result.

It follows from \eqref{eq:p}--\eqref{eq:tri} and $n-j\ge n/2$ that $\max_s p_s\le c_3/\sqrt{j+1}$. Each normalized block has nonnegative entropy, whence
\begin{equation}\label{eq:entropy}
 \copyeq{S(rho_j) >= -sum_s p_s log p_s >= (1/2) log(j+1) - log c_3}
 {S(\rho_j)\ge-\sum_s p_s\log p_s
             \ge \tfrac12\log(j+1)-\log c_3.}
\end{equation}
For $l\ge1$ convolution gives $T_l(1)\ge T_{l-1}$ and $T_l\le3T_{l-1}$. Thus $p_1/p_0\ge1/9$ and $\max p_s=p_0\le9/11$ by symmetry. This supplies a uniform positive lower bound also for small $j$.

For the converse bound in Proposition~\ref{prop:log}, return to the short-index construction. Every contraction against the complement belongs to the open space on the interval. Hence the rank is at most $B(1+j)^d$ and the entropy is at most its logarithm. This proves Proposition~\ref{prop:log}, and applying it to the systems of Section~\ref{sec:sets} completes the proof of Theorem~\ref{thm:four}.

\subsection{Overlap with states of bounded Schmidt rank}

The entropy lower bound in \eqref{eq:entropy} leaves open how much of a state can be captured at low rank. The orthogonal sectors give such a bound even when the zero-energy space is degenerate.

\begin{corollary}[Overlap bound]\label{cor:main-overlap}
Let $\Pi$ be the orthogonal projection onto the ring kernel in the realization of Theorem~\ref{thm:static} for $\copyeq{n >= 2}{n\ge2}$ or of Theorem~\ref{thm:pencil} for $\copyeq{n >= 3}{n\ge3}$. Write $p_i^\downarrow$ for the probabilities in \eqref{eq:p} arranged in decreasing order and padded by zeros. If a unit vector $\phi$ has Schmidt rank at most $r$ across an interval of $j$ sites and its complement, $\copyeq{1 <= j <= n/2}{1\le j\le n/2}$, then
\begin{equation}\label{eq:overlap}
 \copyeq{||Pi phi||^2 <= sum_(i=1)^r p_i^down <= min(1, c_3 r / sqrt(j+1))}
 {\|\Pi\phi\|^2\le\sum_{i=1}^r p_i^\downarrow
          \le\min\{1,c_3 r/\sqrt{j+1}\}.}
\end{equation}
The constant is absolute.
\end{corollary}

\begin{proof}
If $\Pi\phi\ne0$, put $\psi=\Pi\phi/\|\Pi\phi\|$. Let $Q$ be the support projection of the reduced state of $\phi$ on the interval. Since $(Q\otimes\id)\phi=\phi$, Cauchy--Schwarz gives
\begin{equation}\label{eq:compress}
 \copyeq{||Pi phi||^2 = |<phi,psi>|^2 <= Tr(Q rho_j)}
 {\|\Pi\phi\|^2=|\langle\phi,\psi\rangle|^2
             \le\operatorname{Tr}(Q\rho_j),}
\end{equation}
where $\rho_j$ is now the reduced state of $\psi$. In an eigenbasis of $\rho_j$ the diagonal entries of $Q$ lie in $[0,1]$ and sum to at most $r$. The trace is therefore bounded by the sum of the largest $r$ eigenvalues. These eigenvalues come from at most $r$ blocks, and their sum is bounded by the total mass of those blocks. Apply \eqref{eq:p} and the bound on $\max_s p_s$. If $\Pi\phi=0$ the assertion holds directly.
\end{proof}

A periodic matrix product state of bond dimension $\chi$ has coefficients of the form $\operatorname{Tr}(B_1^{a_1}\cdots B_n^{a_n})$ with matrices of size at most $\chi$ on each bond. Its tensors may depend on the site. Expanding the two bond indices at the ends of the interval gives at most $\chi^2$ product terms across the cut. Taking $j=\lfloor n/2\rfloor$, an exact zero-energy vector must have $\copyeq{chi^2 >= 2 floor(n/2) + 1}{\chi^2\ge 2\lfloor n/2\rfloor+1}$, since every block has positive mass. Even squared overlap at least $\varepsilon>0$ with the kernel requires
\begin{equation}\label{eq:bond}
 \copyeq{chi >= sqrt(epsilon/c_3) (floor(n/2)+1)^(1/4)}
 {\chi\ge\sqrt{\varepsilon/c_3}\,(\lfloor n/2\rfloor+1)^{1/4}.}
\end{equation}
For example, apply Theorem~\ref{thm:paths} to $L=\{N\}$ using the test for equality with $N$. The estimate is uniform in $N$, although the local dimension may depend on $N$. Thus the same allowed length as in \cite[Proposition~6.6]{ShRing} can coexist with a different requirement on site-dependent tensors. The estimate concerns overlap with the exact kernel. No lower bound on excitation energies is used or inferred.

\section{Finite calculations}\label{sec:checks}

Run \texttt{python run.py} in the extracted directory with Python 3.10 or later and assertions enabled. The programs use only integer and rational arithmetic and the Python standard library. They test finite parts of the constructions. No finite cutoff is used in the proofs.

\begin{itemize}[leftmargin=*,itemsep=4pt]
\item \texttt{elliptic.py} computes ranks eight and seven for the two lists of eight products in Section~\ref{sec:elliptic}. It obtains the local equations from the first list and tests them at twelve further points. At two, three and four letters the triples of open, pinned and cyclic dimensions are $(8,1,2)$, $(12,1,0)$ and $(16,1,0)$. The two-letter exception concerns the auxiliary space. Every physical ring in Section~\ref{sec:pack} has at least four letters.
\item \texttt{cuts.py} eliminates the scalar version of \eqref{eq:prefix} with cut test (a) alone and with both tests for $2\le n\le5$. At total length $3n$ the respective dimensions before identifying cuts are $18,63,228,765$. After identification all four dimensions are one. For $2\le n\le4$ at this total length, omitting the last-first move leaves $3n$ copies and allowing arbitrary cuts kills every copy. The program also tests multiple marks and checks the origin shifts through $n=9$.
\item \texttt{paths.py} enumerates all configurations of two small sweep machines, including starts in the middle of a sweep. It compares the induced equations with the intended rows for all $81$ coefficient choices at each of the two lengths. It compares the walk and permutation determinants of all $19\,767$ matrices of orders one to three with entries $-1,0,1$, and checks \eqref{eq:layer} on $2\,304$ branching systems. For all $6\,561$ two-by-two affine matrices with these coefficients, three distinct evaluations suffice to compare the degree-two polynomials.
\item \texttt{parameters.py} checks rational completion, the equations for two consecutive polynomial factors, the input suffix at lengths three through seven and the eventual behavior of $30\,948$ periodic signal pairs with specified starting phase.
\item \texttt{exchange.py} compares \eqref{eq:short} with direct elimination for the two oriented constraints after Gram completion. There are $93$ choices of the constant and exceptional list, including repeated parameters, and $1\,671$ evaluations. It also checks that the added exchange lines have no three-site extension.
\item \texttt{intervals.py} checks the connectivity of $58\,591$ classes of open cuts for two through six sites and partitions into at most four runs. It tests digit operations and recomputes the carrier column before and after moving a cut, for two through seven sites. For every block length tuple it tests the transport from the first cell before imposing the final endpoint. Neither test (a) nor test (b) accepts any of the $357\,200$ moves that change the column.
\item \texttt{schmidt.py} forms the tensor of the block, mark and carrier registers alone for $2\le n\le5$. It checks translation, \eqref{eq:p} and the rank lower bound by exact elimination across each interval size up to half the ring. The ranks for these auxiliary tensors need not be those of a full spin state.
\end{itemize}

\phantomsection

\end{document}